\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,bm}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,booktabs,array}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage{fancyhdr}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}\newtheorem*{definition}{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\ii}{\mathrm i}

\newcommand{\tr}{\operatorname{tr}}

\newcommand{\dd}{\mathrm d}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\mbox{arXiv:#1}}}
\allowdisplaybreaks[2]

\newcommand{\esssup}{\operatorname*{ess\,sup}}

\newcommand{\ran}{\operatorname{ran}}

\newcommand{\one}{\mathbf 1}

\hypersetup{pdfauthor={Yangcheng Li},pdftitle={Tensor Waves and Static Attraction from Causal Response to Conserved Sources},pdfsubject={Spin-two exchange, propagation cones and positive matrix measures},pdfdisplaydoctitle=true}
\title{\vspace{-1.6em}\bfseries Tensor Waves and Static Attraction\\[.14em] from Causal Response to Conserved Sources}
\author{Yangcheng Li\\[.3em]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou, China\\[.15em]
\small\href{mailto:liyc@m.scnu.edu.cn}{\texttt{liyc@m.scnu.edu.cn}}}
\date{}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Tr}{\operatorname{Tr}}

\newcommand{\cT}{\mathcal T}
\newcommand{\cK}{\mathcal K}
\newcommand{\cI}{\mathcal I}
\newcommand{\cE}{\mathcal E}
\newcommand{\cM}{\mathcal M}

\begin{document}
\maketitle
\thispagestyle{plain}
\vspace{-1.1em}
\begin{abstract}
When do tensor waves determine the static attraction between two resting sources? We prescribe the delayed exchange on conserved stresses by a positive matrix measure of squared speeds on the transverse traceless plane. The speeds, polarizations and weights may depend on direction. We characterize exactly when an instantaneous term makes the exchange causal. The first three moments must be scalar on the polarization plane and independent of direction. The higher moments satisfy homogeneous polynomial conditions. Conversely these conditions, with a bound on the speeds, give a completion in the sharp propagation cone. The first moment fixes the static density coefficient. The inverse moment governing the static shear can remain anisotropic. One static shear measurement at equality in a moment inequality forces a single speed in every direction. We classify all spectra with at most two speeds per direction and exhibit the first polarization splitting on a fixed list of speeds. Finally we quantify the error in interchanging the static and long-wavelength limits and construct a positive local system in which the two limits differ despite exact finite propagation.
\end{abstract}

\noindent\textbf{Keywords.} Tensor waves, static attraction, conserved sources, finite propagation, matrix moments, inverse problems.

\section{Introduction}

A pressureless point mass at rest has no spatial stress. Its projection onto the two transverse traceless polarizations of a gravitational wave is zero. Yet in linearized general relativity the normalization of these waves and the force between two resting masses are tied to the same coupling. How much of this relation follows from the support of the response, before choosing a field equation for the metric?

Consider first a single wave with speed $c$ and response $Z/(z_{\rm L}^2+c^2|p|^2)$ at positive Laplace frequency $z_{\rm L}$. Normalize the two polarization tensors to have squared norm two, and use the same stress units at emission and detection. In the exchange convention below the static coefficient is $g=c^2 Z$. The stationary interaction energy carries the coefficient $-g$. A single measured front cannot be substituted for $c$ in this formula when more waves are present. In fact even the individual polarizations at a given speed need not have equal weight.

We allow a continuum of speeds. In each direction $n$ let $H_n(\dd a)$ be the matrix of residues at squared speed $a$. For a transverse traceless polarization $E$ with $E:E=1$, put
\[
 \dd\nu_{n,E}(a)=\tfrac12 E:H_n(\dd a)E .
\]
The central result is that a finite propagation cone for the completed exchange forces
\begin{equation}\label{eq:three}
 \int \dd\nu_{n,E}=m_0,\qquad
 \int a\,\dd\nu_{n,E}=m_1,\qquad
 \int a^2\,\dd\nu_{n,E}=m_2
\end{equation}
with the \emph{same three numbers} for all polarizations and almost every direction. In particular the static density coefficient is
\begin{equation}\label{eq:g}
                         g=m_1 .
\end{equation}
The moment $m_1$ weights a residue by the square of its speed. The inverse moment $\int a^{-1}\dd\nu_{n,E}$ has a different meaning. It measures a static shear response and can vary with both $n$ and $E$. Its minimum at fixed $m_0,m_1$ has an unusual consequence. Attainment in a single polarization in one direction determines the entire speed distribution in every direction, with the representative convention made precise below.

\subsection{What is assumed and what is recovered}

We assume translation invariance, linear response, symmetric conserved preparations, and a specified form of the complete delayed signal. In this form the dispersion on each contributing sheet is homogeneous of degree one in spatial momentum. The measure is real symmetric, positive and even in direction. We allow polarization mixing, continuous spectra and arbitrarily small positive speeds. We do not assume rotational invariance of the measure, a finite number of sheets, a common wave speed, a local inverse propagator, or an a priori bound on the fastest wave.

There are two separate issues of causality. First, can the prescribed signal at strictly positive times be completed by terms at time zero so that separated conserved preparations have finite propagation? Second, if it can, what freedom remains in the static force? Theorem~\ref{thm:main} gives a necessary and sufficient moment criterion for the first question. Theorem~\ref{thm:static} answers the second. In particular, the tensor potential obtained by spatial projection need not by itself have cone support.

The distinction between a fixed list of speeds and a fixed number of speeds is important. With at most three fixed speeds every residue is isotropic on the transverse traceless plane. Four fixed speeds allow unequal polarization weights. With just two speeds allowed to move with direction, both speeds can already be anisotropic. We give a complete parametrization of this last case. For scalar weights on a fixed list of $N\ge4$ squared speeds, we also determine the optimal number $(N-2)(2N-5)$ of directions for reconstructing the static shear. We also address a separate limitation on the inference of a force. A scaling limit of dynamic data at positive frequency may have discarded a slower degree of freedom. Even strict finite propagation of the microscopic equations does not exclude this error.

\subsection{Related work and the contribution of this paper}

The long-range implications of massless spin two have a substantial history. Weinberg's soft-particle argument \cite{Weinberg} uses scattering amplitudes. Hertzberg and Sandora \cite[Appendix, Eqs.~(34)--(41)]{HS} analyze cancellation of spatial nonlocalities in tree exchange. In particular their Eq.~(38), with the standard conservation normalization in Eqs.~(40)--(41), already relates the inverse-square momentum coefficient in the density sector to the squared wave speed. Hertzberg, Litterer and Sandora \cite{HLS} study two-helicity gravitational exchange in classes of quadratic Lagrangians. The single-speed normalization is an antecedent of the problem studied here.

Chu and Liu \cite{CL} show explicitly how acausal parts of the spatially projected wave cancel in the linearized tidal field. The distinction between gravitational radiation and the Newtonian coupling also enters binary-pulsar analyses \cite{BJV}. A kinetic coefficient in a wave action, an outgoing amplitude, a radiated power and a residue in a stress response have different normalizations. For example a three-dimensional impulse with denominator $z_{\rm L}^2+c^2|p|^2$ and numerator $Z$ gives the outgoing factor $Z/(4\pi c^2 r)$ multiplying $\delta(t-r/c)$ at distance $r$. Equation \eqref{eq:g} uses the residue in the denominator convention just stated. Additional spin sectors in theories such as Einstein--aether gravity \cite{Jacobson} change the delayed exchange. Directional dispersion and birefringence have also been studied in effective field theories \cite{KM}. Our hypotheses restrict the form and coupling of the delayed modes and do not cover arbitrary modified gravity.

The starting points within the \emph{Relational Dynamics} project are the one-speed cancellation and slow-mode example in \cite[Vol.~9, \S X.7]{RD}, the conserved-potential argument in \cite[Vol.~11, \S\S AY.49--51]{RD} and the single-cone rigidity and contact lifting results in \cite[Vol.~14, P524--P527]{RD}. The last results also allow different numerators on the two frequency sheets of a single wave. Here we impose the even, reciprocal spectral form below and allow many speeds. We include a proof of the contact lifting result for completeness. The matrix bound for a different class of direct shear measurements in \cite[Vol.~14, P508--P510]{RD} does not assume the conserved-source completion used here.

The inverse problem in \cite{RD05} starts with a local canonical generator and reconstructs its linearized dynamics from constraints and matter data. In \cite{RD06} the unknown is a common metric in the matter actions. In \cite{RD08} it is a nonlinear variational field equation. In the present problem stress conservation and a common calibration are inputs. Our unknowns are the admissible wave measures and the long-range part of their causal completion. They need not correspond to a single metric.

The polynomial conditions below are related to the classical moment conditions for the range of the Radon transform \cite{Helgason,Ludwig}. Our proof uses one-dimensional Fourier support and a separate rigidity argument on the polarization plane. The scalar inequalities and the Jacobi matrix used later belong to classical moment and quadrature theory \cite{GM}. What makes them constrain \emph{different} measurements here is the common triple \eqref{eq:three}.

\section{Causal completion of a tensor spectrum}\label{sec:statement}

Use inverse Fourier waves $e^{\ii p\cdot x-\ii zt}$ in three spatial dimensions and write
\[
 q=(-z,p),\qquad s=|p|^2,\qquad n=p/|p|,\qquad P_n=I-nn^\top .
\]
A stress is a symmetric four by four matrix $T$ with time component $\rho$, mixed column $j$ and spatial block $S$. Conservation is
\begin{equation}\label{eq:cons}
 Tq=0,\qquad Sp=zj,\qquad p\cdot j=z\rho .
\end{equation}
We use bilinear notation with the receiver $T'$ evaluated at $-q$ and the source $T$ at $q$. For real profiles the first argument is therefore conjugated in the Fourier pairing. The spatial matrix product $S':S$ is the Frobenius pairing. Denote by
\begin{equation}\label{eq:proj}
 \cT_n=\{S\in\Sym_3(\R):Sn=0,\ \tr S=0\},\qquad
 \Pi_n S=P_nSP_n-\tfrac12 P_n\tr(P_nS)
\end{equation}
the transverse traceless (TT) plane and its orthogonal projector. Put $Q_n=2\Pi_n$. If $E_\lambda:E_\mu=2\delta_{\lambda\mu}$ is a polarization basis then $Q_n=\sum_{\lambda=1}^2 E_\lambda\otimes E_\lambda$ as an operator.

\begin{definition}[Wave data]
For almost every $n\in\mathbb S^2$ let $H_n$ be a finite positive semidefinite real symmetric operator-valued Borel measure on $a\in(0,\infty)$ acting on $\Sym_3(\R)$. We assume weak measurability in $n$ and
\begin{equation}\label{eq:spec}
 H_{-n}=H_n,\qquad H_n=\Pi_n H_n\Pi_n,\qquad
 \esssup_n\Tr H_n((0,\infty))<\infty .
\end{equation}
Here $\Tr$ denotes the trace of an operator on the matrix space. Define
\begin{align}
 G_a(t,p)&=\one_{t>0}\frac{\sin(t\sqrt{as})}{\sqrt{as}},
 & R_a(z,p)&=\frac1{as-(z+\ii0)^2},\label{eq:wave}\\
 \cK_H(t,p)&=\int G_a(t,p)\,H_n(\dd a).
 \label{eq:kernel}
\end{align}
Time Fourier transformation of $G_a$ gives $R_a$. The bound $|G_a|\le t$ for $t>0$ defines \eqref{eq:kernel} by ordinary integration even for an unbounded set of speeds $\sqrt a$. We use Lebesgue measure in spatial momentum and include no separate term supported at $p=0$ in the wave data.
\end{definition}

\begin{definition}[Completion]
The prescribed exchange is $S':\widehat{\cK}_H S$ plus an arbitrary translation invariant tempered bilinear kernel $\cI(T',T)$ supported at $t=0$. Such an instantaneous term is polynomial in $z$ with tempered spatial coefficients. It may be spatially nonlocal. A \emph{contact} is supported at the spacetime origin, so its Fourier transform is polynomial jointly in $z,p$.

A completion is causal with speed bound $C>0$ if the pairing vanishes for all smooth compactly supported conserved sources and receivers whenever no point of the receiver support belongs to the translate of
\[
 \Gamma_C=\{(t,x):t\ge0,\ |x|\le Ct\}
\]
by any point of the source support.
\end{definition}

The cone is required only after testing on conserved pairs. The distribution structure used in the definition follows from finite order in the transverse time variable for a tempered distribution supported on a hyperplane. Equivalently, subtract the finite Taylor jet of a test function in time, multiply the remainder by cutoffs shrinking to the hyperplane and use the distribution order bound \cite{Hormander}.

\subsection{Two families of compact tests}

Let $J_p v=p\times v$. For each constant symmetric spatial matrix $U$ define the two polynomial stress symbols
\begin{equation}\label{eq:programs}
 \cE_U=(p^\top U p,zUp,z^2U),\qquad
 \cM_U=(0,0,J_p U J_p^\top).
\end{equation}
Each acts on an arbitrary compact smooth scalar potential by differentiation. We call these the electric and magnetic tests. Both are conserved identically and preserve supports. In particular the electric test prepares a signed density variation of zero integral. It does not require switching an isolated rest mass on and off. The magnetic test is a spatial double curl. On the transverse plane $J_p$ is $|p|$ times a quarter turn, whence
\begin{equation}\label{eq:magic}
 \Pi_n(J_p U J_p^\top)=-s\Pi_n U .
\end{equation}
For $t>0$ the kernels of the $\cM,\cM$, $\cE,\cM$ and $\cE,\cE$ pairings, with $U',U$ suppressed, are respectively
\begin{equation}\label{eq:threeprobes}
 B_0,\quad -B_1,\quad B_2,\qquad
 B_l(t,p)=s^2\int a^l G_a(t,p)\,H_n(\dd a).
\end{equation}
Until bounded speed is established, the last two expressions mean time derivatives of \eqref{eq:kernel} on the open half-line, or limits after truncating the measure. Indeed $z^2$ acts there by $-\partial_t^2$. The $B_0$ formula always holds as an ordinary integral.

\begin{theorem}[Criterion and least propagation speed]\label{thm:main}
Under \eqref{eq:spec} the following are equivalent for $C>0$.
\begin{enumerate}
\item There exists a causal completion with speed bound $C$ on all conserved pairs.
\item On $t>0$ the three families \eqref{eq:threeprobes} have spatial support in $|x|\le Ct$ as distributions, for all $U',U$.
\item The measures are supported on $0<a\le C^2$ for almost every $n$. Their moments $H_j(n)=\int a^j H_n(\dd a)$ satisfy
\begin{align}
 H_j(n)&=m_j Q_n \quad (j=0,1,2),\qquad m_j\ \text{constant},\label{eq:low}\\
 |p|^{2j}H_j(\widehat p)&\text{ agrees a.e. with a homogeneous matrix polynomial
 of degree }2j\quad (j\ge3).\label{eq:high}
\end{align}
\end{enumerate}
When a finite cone exists, the infimum of the admissible speeds is the essential supremum over directions of the largest speed in the support, using zero for an empty measure. For nonzero data this infimum is attained.
\end{theorem}

There is a useful equivalent formulation of condition 3. The three low moments must pass a quartic polynomial test, and the later moments enter at successive even degrees. The scalar, direction-independent form of the first three moments is a consequence of the TT constraints. The higher polynomials need not be multiples of $Q_n$.

\subsection{The static coefficients}

For two conserved tensors introduce the bilinear expressions
\begin{align}
 A&=2S':S-\tr S'\tr S,\nonumber\\
 B&=\rho'\tr S+\rho\tr S'-4j'\cdot j,\qquad D=\rho'\rho .
 \label{eq:ABD}
\end{align}
The sign throughout is that of a positive density exchange. With the usual negative sign in the stationary cross energy a positive coefficient gives attraction.

\begin{theorem}[Completion and static attraction]\label{thm:static}
Assume condition 3 of Theorem~\ref{thm:main}. One causal completion is obtained by adding
\begin{equation}\label{eq:instant}
 \cI_*=\frac{m_0 B+m_1 D}{s}
        +m_0\frac{(p\cdot j')(p\cdot j)}{s^2}.
\end{equation}
Any other causal completion agrees with this one up to a contact on conserved pairs. In particular, for almost every nonzero static momentum $p$, where $Sp=S'p=0$ and $p\cdot j=p\cdot j'=0$, the nonlocal exchange is
\begin{equation}\label{eq:static}
 \frac{1}{s}\big[S':H_{-1}(n)S+m_0 B+m_1 D\big],
 \qquad H_{-1}(n)=\int a^{-1}H_n(\dd a),
\end{equation}
modulo the restriction of a polynomial on the original stress entries. For the full static tensor formula assume the inverse moment is finite and locally integrable in direction. The density coefficient $g=m_1$ needs no inverse moment. If the wave measure is nonzero then $g>0$. With a decaying stationary kernel and the stated energy convention, two resting masses $M,M'$ at distance $r>0$ have cross energy
\begin{equation}\label{eq:newton}
                  -\frac{m_1 MM'}{4\pi r}.
\end{equation}
\end{theorem}

At fixed $p\ne0$, the static wave value means the limit from $z=\ii z_{\rm L}$, $z_{\rm L}\downarrow0$, on the indicated entries. The instantaneous formula is read on conserved data using a spatial pivot as explained in Section~\ref{sec:contact}. In extending this reading to eternal sources we exclude independent distributions at $p=0$, which would be polynomial in position. A new rule imposed only for eternal sources is not tested by the theorem.

\begin{remark}[Normalization]
For $H_n=Z Q_n\,\delta_{c^2}$, \eqref{eq:static} gives $g=c^2Z$. At $c=1$, $A+B+D$ equals twice the standard trace-reversed contraction with signature $(+---)$. Using the orthogonal projector $\Pi_n$ in place of $Q_n$ with the same numerical residue would halve the density coefficient. In conventional Newtonian units \eqref{eq:newton} gives $G_{\rm N}=m_1/(4\pi)$ for these calibrated sources.
\end{remark}

\section{What the positive-time cone forces}\label{sec:necessity}

\subsection{Bounding the speed before taking moments}

If condition 1 holds, insert each of the polynomial operators \eqref{eq:programs} at both ends. The resulting scalar kernels have cone support. Indeed one may shrink a compact scalar source to a point and test the receiver off the cone. Differentiation has not enlarged either support. Restricting to $t>0$ removes every instantaneous term. This gives condition 2.

\begin{lemma}[No hidden faster component]\label{lem:cap}
For measures satisfying \eqref{eq:spec}, the positive-time cone bound on the magnetic--magnetic tests alone implies $H_n((C^2,\infty))=0$ for almost every $n$.
\end{lemma}
\begin{proof}
Sum matched magnetic tests over an orthonormal basis of spatial symmetric matrices. Average the resulting scalar kernel over rotations of space. The average measure is
\[
 \mu(\dd a)=\int_{\mathbb S^2}\Tr H_n(\dd a)\,\frac{\dd n}{4\pi}.
\]
It is positive and finite. For fixed $t>0$ let $\sigma_R$ be the uniform probability measure on the sphere of radius $R$, and define the radial spatial measure
\[
             L_t=t\int \sigma_{t\sqrt a}\,\mu(\dd a).
\]
Its spatial transform is $\int G_a(t,p)\,\mu(\dd a)$ by the spherical mean formula. Thus the averaged test is $\Delta^2 L_t$. The asserted support holds for each fixed $t>0$, since $B_0(t,\cdot)$ is continuous in time with values in tempered distributions by $|G_a|\le t$.

On the open exterior $r=|x|>Ct$, $L_t$ is biharmonic. By interior elliptic regularity it has a smooth radial density $h(r)$ there. Equivalently, on radial tests the distributional equation is $(r h)^{(4)}=0$ since $\Delta h=(rh)''/r$. Hence
\[
               h(r)=d_{-1}/r+d_0+d_1r+d_2r^2 .
\]
No nonzero such density is a finite measure on this exterior. Consequently $0=L_t(\{r>Ct\})=t\mu((C^2,\infty))$. Positivity first removes the angular average and then allows the matrix trace to be removed, proving the lemma.
\end{proof}

This argument uses the double curl before making a time expansion. With only electric tests the high-speed tail can be very different, as shown in Section~\ref{sec:electric}.

\subsection{A polynomial of degree four}

\begin{lemma}[Rigidity of a quartic TT operator]\label{lem:quartic}
Let $W(p)$ be a real self-adjoint operator on $\Sym_3(\R)$ whose entries are homogeneous polynomials of degree four in $p$. Suppose $W(p)=\Pi_nW(p)\Pi_n$ for $p\ne0$. Then
\[
                         W(p)=b s^2 Q_n
\]
for a real constant $b$. Conversely this formula gives a polynomial operator.
\end{lemma}
\begin{proof}
Put $F(p,u)=uu^\top:W(p)uu^\top$. This polynomial has degree four in each variable. Transversality gives $F(p,u+\lambda p)=F(p,u)$. For $\tau\ne0$ it follows that
\[
     F(p+\tau u,u)=\tau^{-4}F(p+\tau u,p).
\]
The left side is a polynomial in $\tau$ and the right side stays bounded at infinity. Thus $F(p+\tau u,u)=F(p,u)$ as well. This equal-degree argument is related to the shear invariance in \cite[Vol.~9, \S AF.16]{RD}. The two shears generate $\mathrm{SL}_2(\R)$ on the pair of columns. Any two independent pairs with the same cross product are related by such a matrix. Consequently $F(p,u)=f(p\times u)$ on independent pairs, with $f$ even and homogeneous of degree four.

For orthogonal unit vectors $x,y$ put $n=x\times y$. The TT projections of $xx^\top$ and $yy^\top$ onto $\cT_n$ are negatives of one another. Thus $F(n,x)=F(n,y)$ and $f(y)=f(x)$. A common perpendicular shows that $f$ is constant on the unit sphere. Hence $F(p,u)=b|p\times u|^4$. Directly,
\[
 uu^\top:Q_n uu^\top=|P_nu|^4.
\]
For fixed $n$, the matrices $\Pi_n(uu^\top)$ cover the TT plane. In a transverse orthonormal basis this is the map $(v_1,v_2)\mapsto ((v_1^2-v_2^2)/2,v_1v_2)$ in its two coordinates. Polarization now proves the operator equality. Conversely the formula for $P_n$ in \eqref{eq:proj} has denominator $s$, so $s^2Q_n$ is polynomial.
\end{proof}

\subsection{Time derivatives at the vertex of the cone}

After Lemma~\ref{lem:cap}, the three expressions in \eqref{eq:threeprobes} are smooth right up to zero from positive time as spatial tempered distributions. For $l=0,1,2$ and $k\ge0$,
\begin{equation}\label{eq:jets}
 \partial_t^{2k+1}B_l(0+,p)=(-1)^k s^{k+2} H_{k+l}(n).
\end{equation}
Every differentiation is justified by the bound on speeds, polynomial growth in $p$ and \eqref{eq:spec}. These are derivatives of the positive-time functions, without boundary delta functions. Any spatial test supported away from zero pairs to zero for all sufficiently small positive $t$. All the derivatives in \eqref{eq:jets} therefore have inverse spatial transform supported at the origin. A distribution supported at one point is a finite linear combination of derivatives of a point mass \cite{Hormander}. Its transform is a polynomial, homogeneous here by scaling.

Taking $k=0$ gives three quartics. Their TT identities, initially valid almost everywhere, extend to every $p\ne0$ for the polynomial representatives. Lemma~\ref{lem:quartic} gives \eqref{eq:low}. Taking $l=2$ and $k\ge1$ gives \eqref{eq:high}. This proves necessity.

\begin{remark}[Directional representatives]\label{rem:directions}
All the conditions on measurable data refer to a common set of full surface measure. When condition 3 holds, view the measures on the compact interval $[0,C^2]$. Every moment has a continuous representative on the sphere. Approximation of continuous functions by polynomials and the common mass bound give a unique weakly continuous representative on this closed interval, including at exceptional directions. More explicitly, take directions of full measure converging to the desired point. Every weak limit has the specified moments and compact moment determinacy makes the limit unique. It remains positive and TT. At exceptional directions this extension may acquire an atom at zero. A directional inverse moment will then be interpreted as $+\infty$ in any polarization seeing that atom. A reading in a single direction below refers to this representative or to continuous data there.
\end{remark}

\section{Constructing a completion in the same cone}\label{sec:suff}

The converse requires a support estimate with the prescribed speed. Merely expanding in time and bounding complex polynomial coefficients by a dimension-dependent exponential would enlarge the candidate cone. We use a one-variable argument on each family of parallel lines.

\begin{lemma}[Support from polynomial moments]\label{lem:PW}
Let $D_n(\dd a)$ be finite signed matrix measures on $[0,C^2]$, uniformly bounded in total variation. Suppose for every $j\ge0$ the function
\[
            P_j(p)=s^j\int a^j D_n(\dd a)
\]
agrees almost everywhere with a homogeneous polynomial of degree $2j$. Then $\int G_a(t,p)D_n(\dd a)$, with $G_0(t,p)=t$ for $t>0$, has inverse spatial transform supported in $|x|\le Ct$ at each $t>0$.
\end{lemma}

\begin{proof}
Work entrywise. By continuity the polynomial representative obeys $|P_j(p)|\le M C^{2j}|p|^{2j}$ on all real $p$, with a common $M$. For $t>0$ the series
\begin{equation}\label{eq:series}
                  \sum_{j=0}^\infty
       \frac{(-1)^j t^{2j+1}}{(2j+1)!}\,P_j(p)
\end{equation}
converges on real compact sets and equals the claimed multiplier almost everywhere. Its continuous sum is bounded by $Mt$ on real space.

Fix a real unit vector $e$ and real $\xi\perp e$. We show that \eqref{eq:series} on $p=\xi+\zeta e$ is entire of exponential type at most $Ct$ in $\zeta$. For $\delta>0$ the polynomial $b_j(v)=P_j(e+v\xi)$ is bounded on $[-\delta,\delta]$ by $M[C(1+\delta|\xi|)]^{2j}$. If $v=\delta(w+w^{-1})/2$, $|w|\ge1$, the same bound multiplied by $|w|^{2j}$ holds at $v$. Indeed apply the maximum principle on the exterior disk, including infinity, to $w^{-2j}b_j(\delta(w+w^{-1})/2)$.

For $\zeta\ne0$ use $P_j(\xi+\zeta e)=\zeta^{2j}b_j(1/\zeta)$. On large circles $|\zeta|=R$ the corresponding $|w|$ tends uniformly to one as $R\to\infty$. The bounds on any sufficiently large fixed circle and the maximum principle give normal convergence inside. Summing the bounds on growing circles gives exponential type at most $Ct(1+\delta|\xi|)$. Let $\delta\downarrow0$. The inverse transform in this line variable is supported on $[-Ct,Ct]$. Indeed, multiply the sum by $\sin(\epsilon\zeta)/(\epsilon\zeta)$, apply the one-dimensional $L^2$ Paley--Wiener theorem \cite{PW} at type $Ct+\epsilon$, and let $\epsilon\downarrow0$ in tempered distributions. Pairing with a test outside the slab $|x\cdot e|\le Ct$ and transforming the transverse variables first proves the corresponding slab support by Fubini, using the real bound $Mt$. Intersect the slabs over a dense set of $e$ to get the ball.
\end{proof}

\subsection{The one-speed identity}

For the conserved stresses of \eqref{eq:cons}, expansion of the TT projector gives
\begin{equation}\label{eq:AB}
         S':Q_n S=A+(z^2/s)B+(z^4/s^2)D .
\end{equation}
Indeed $2S':P_n S P_n$ contains the terms $-4(S'p)\cdot(Sp)/s$ and $2(p^\top S'p)(p^\top Sp)/s^2$. The trace subtraction leaves just one copy of the last product and adds the two mixed traces. Consequently
\begin{equation}\label{eq:split}
 R_a(A+aB+a^2D)
 =
 R_a\,S':Q_n S+\frac{B+aD}{s}
                   +\frac{(p\cdot j')(p\cdot j)}{s^2}.
\end{equation}
Here $(as-z^2)R_a=1$, and $z^2D=(p\cdot j')(p\cdot j)$ on conserved data. The rightmost two terms are instantaneous. Their spatial singularities have size at most a constant times $|p|^{-2}$ in the original tensor entries, locally integrable in three dimensions. The wave factors extend through $p=0$ by their sine kernels. Thus the identity on compact conserved tests extends through zero momentum by ordinary integration. The left side has cone speed $\sqrt a$ on arbitrary tensor entries, since its numerator is constant in the frequency and momentum.

\subsection{Removing two moments}

Assume condition 3 of Theorem~\ref{thm:main}. Choose any two distinct numbers $a_1,a_2$ in $(0,C^2]$ and real $b_1,b_2$ solving
\[
 b_1+b_2=m_0,\qquad a_1 b_1+a_2 b_2=m_1 .
\]
Only this auxiliary subtraction uses possibly signed weights. Define
\[
 D_n(\dd a)=H_n(\dd a)-Q_n\sum_{i=1}^2 b_i\delta_{a_i}(\dd a).
\]
Its moments of order zero and one vanish. The second moment multiplied by $s^2$ is polynomial by Lemma~\ref{lem:quartic}. For $j\ge3$ use \eqref{eq:high} and the polynomial $s^{j-2}(s^2Q_n)$. Lemma~\ref{lem:PW} applies to the remainder even on unconstrained spatial stresses. Its time extension by zero is causal, since its multiplier is $O(t)$ uniformly on the real momentum space as $t\downarrow0$.

To this remainder add the two left sides of \eqref{eq:split} with coefficients $b_i$. The result is causal with bound $C$ and on conserved pairs equals the prescribed wave exchange plus \eqref{eq:instant}. This proves sufficiency and the construction in Theorem~\ref{thm:static}. Lemma~\ref{lem:cap} gives the lower bound on the cone. For nonzero data the essential upper speed is positive, and condition 3 still holds at this very bound. This finishes the proof of Theorem~\ref{thm:main}.

\begin{remark}
For a known upper speed, the sufficiency proof uses only polynomiality of $s^jH_j$ for $j\ge2$ and the two low moments $H_0,H_1$. The equality for $H_2$ follows automatically from that polynomiality. No angular derivatives of $H_n$ were assumed.
\end{remark}

\section{Uniqueness on conserved pairs}\label{sec:contact}

It is tempting to conclude that two completions differ by a polynomial because their difference is instantaneous and causal. There is a qualification. Causality was assumed only on conserved tests, and these do not allow independent variation of all ten entries. We supply the lifting argument of \cite[Vol.~14, P525]{RD} in the present notation.

\begin{lemma}[Contact on the conserved subspace]\label{lem:contact}
Suppose an instantaneous tempered bilinear multiplier $D_0$ satisfies the cone support condition on compact conserved pairs. There is a polynomial bilinear form $L(q)$ on the original tensor entries such that $D_0$ and $L$ agree on all these pairs.
\end{lemma}

\begin{proof}
\emph{Polynomial tests.}
Complexify the vector spaces and use the coordinate pairing. For skew matrices $F,G$ of size four, define
\[
             B_{FG}=(Fq)\odot(Gq),\qquad
             u\odot v=(uv^\top+vu^\top)/2 .
\]
These symbols generate conserved stresses on compact scalar potentials. Inserting two of them in $D_0$ gives a distribution supported both in a finite cone and at time zero. Thus every $D_0(B_{FG},B_{F'G'})$ is a polynomial.

\emph{Local representatives.}
Let $V=\C^4$, $W=\Sym^2 V$ and $R=\C[q_0,q_1,q_2,q_3]$. Where $q_i\ne0$, the three vectors $e_j-(q_j/q_i)e_i$ for $j\ne i$ span $q^\perp$ and each is $Fq/q_i$ for a constant skew $F$. Their symmetric products span the conserved tensors. The expansion of a conserved tensor in this basis uses exactly its entries off row and column $i$, with both orders of the two indices summed. This gives a representative $L_i$ in $W\otimes W$ with coefficients in $R[q_i^{-1}]$. It works as a distributional identity on that chart. Two such forms agree on the conserved spaces on overlaps, also as rational identities.

\emph{Removing denominators.}
Let $d:V\to W$ be $v\mapsto q\odot v$. Its image annihilates conserved tensors. On every chart $d$ is split injective by reading the entries in row $i$, and its image is the entire annihilator. Consider
\[
 V\otimes V\xrightarrow{\alpha}(V\otimes W)\oplus(W\otimes V)
                \xrightarrow{\beta} W\otimes W ,
\]
where $\alpha b=((1\otimes d)b,-(d\otimes1)b)$ and
$\beta(f,g)=(d\otimes1)f+(1\otimes d)g$. On any nonempty chart intersection $\alpha$ is injective, $\ker\beta=\ran\alpha$, and $\ran\beta$ consists of forms vanishing on the conserved pairs. All three assertions follow by splitting each $W$ into $dV$ and a complement.

For clarity, an alternating array of degree $k$ assigns an entry to each intersection of $k+1$ charts, with only those $k+1$ coordinate denominators allowed. Write $\partial$ for the alternating sum over omission of one index. For free coefficient modules every closed array of degree one or two is a coboundary. To see this, consider a single Laurent monomial. Its set $M$ of negative exponents must lie in the chart index set. If $M$ contains all four indices the monomial cannot occur in the two degrees under consideration. Otherwise choose $j\notin M$ and insert $j$ as the first index, with repeated indices giving zero. This map $h$ respects the permitted denominators and $\partial h+h\partial=1$ in positive degrees. Apply it separately to the finitely many monomials.

For the array of representatives write $\partial L_i=\beta b$ in array notation, then $\partial b=\alpha a$ and $\partial a=0$. Write $a=\partial e$, and next $b-\alpha e=\partial f$. The corrected representatives $L_i-\beta f_i$ now agree on intersections. Their common coefficients belong to $\bigcap_i R[q_i^{-1}]=R$. This gives one polynomial form away from the frequency-momentum origin.

\emph{The origin.}
After contraction with any two smooth compact conserved tests the difference from the polynomial is supported at $q=0$. It is smooth in real $z$ as a spatial distribution, since the original instantaneous multiplier was polynomial in $z$ before multiplication by the test transforms. Such a family supported at $z=0$ is zero. This proves the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:static}]
The construction in Section~\ref{sec:suff} gives \eqref{eq:instant}. The difference of two completions is instantaneous and causal on conserved tests with the larger of the two speed bounds. Apply Lemma~\ref{lem:contact}. For $p_i\ne0$ take a spatial pivot in its proof. On this chart the conserved basis is polynomial in $z$, so one can evaluate the instantaneous identity coefficient by coefficient at $z=0$. The wave contribution at $z=\ii z_{\rm L}$ converges to $H_{-1}/s$ by monotone convergence of its diagonal forms and polarization under the stated integrability assumption. For a density reading choose the chart continuation of a pure density, with spatial block of order $z^2$ and current of order $z$ at fixed $p$. The wave term is then $O(z_{\rm L}^2)$ by the total mass bound. It vanishes without any inverse-moment assumption. Since $p\cdot j=p\cdot j'=0$ at zero frequency, \eqref{eq:static} follows. For densities a contact restricts to a polynomial in $p$. The decaying Green function of $-\Delta$ is $1/(4\pi r)$, proving \eqref{eq:newton}. Positivity and $a>0$ give $m_1>0$ for nonzero data.
\end{proof}

\subsection{A separated measurement}

The density coefficient has a direct test on compact variations \cite[Vol.~9, \S X.7]{RD}. Take $U=U'=e_3e_3^\top$ in \eqref{eq:programs} on the electric legs. Their static multiplier away from contacts is $g p_3^4/s$. Use smooth radial spatial profiles of integral one in balls of radius $b$ whose centers are separated by $d e_3$, $d>2b$. The separated value equals
\begin{equation}\label{eq:early}
                      \frac{24g}{4\pi d^5}.
\end{equation}
Indeed the fourth axial derivative of $1/(4\pi r)$ is harmonic off zero and has this value on the axis after multiplication by $g$. The mean value property applies on both balls. If only the instantaneous density coefficient of a completed response is changed by $\delta g$, the same experiment gives $24\delta g/(4\pi d^5)$ before the wave arrives. Start the source at zero and hold its time profile equal to one on a smooth receiver window of integral one before $(d-2b)/C$. Extra time derivatives of instantaneous terms vanish on that window. This argument tests a change of the completion at fixed delayed data. The measured quadrupoles have zero net mass.

\section{How many speeds can a static test detect?}\label{sec:inverse}

Assume a nonzero causal spectrum and use the directional convention of Remark~\ref{rem:directions}. For a unit $E\in\cT_n$ define
\begin{equation}\label{eq:sca}
 h(n,E)=\int a^{-1}\dd\nu_{n,E}(a),\qquad
 \bar a=\frac{m_1}{m_0},\qquad
 V=m_2-\frac{m_1^2}{m_0},\qquad v=V/m_0 .
\end{equation}
The static coefficient on a pure unit TT stress after stripping $1/s$ is $2h$. The density coefficient gives $m_1$, and the coefficient of the current pairing gives $-4m_0$. We assume these leading coefficients are identified, for instance by taking the long-wavelength limit to remove polynomial contacts.

\begin{theorem}[One shear test for a common speed]\label{thm:oneshear}
In every direction and unit TT polarization,
\begin{equation}\label{eq:defect}
 \delta(n,E):=\bar a^2 h(n,E)-m_1
   =\int\frac{(a-\bar a)^2}{a}\,\dd\nu_{n,E}(a)\ge0 .
\end{equation}
If $h=m_0^2/m_1$ for just one such test, then $H_n=m_0 Q_n\delta_{\bar a}$ for every direction. Conversely this spectrum gives equality in every test. If $a\le b=C^2$ then one reading with finite $\delta$ implies, for every other unit TT test $(n',E')$ and $d>0$,
\begin{equation}\label{eq:stability}
 \nu_{n',E'}\{|a-\bar a|\ge d\}
 \le \frac{V}{d^2}\le \frac{b\,\delta(n,E)}{d^2}.
\end{equation}
When all squared speeds are also at least $\ell>0$,
\begin{equation}\label{eq:gapped}
 \ell\delta(n,E)\le V\le b\delta(n,E),\qquad
 \delta(n',E')\le(b/\ell)\delta(n,E).
\end{equation}
\end{theorem}
\begin{proof}
Expand the square in \eqref{eq:defect} and use \eqref{eq:three}. The unweighted integral of $(a-\bar a)^2$ is $V$ in every measurement. This gives the bounds and the tail estimate directly. Equality in one measurement makes $V=0$. Positivity then places every scalar measure at $\bar a$. Polarization and the fixed zeroth moment give the matrix identity. The converse follows by substitution.
\end{proof}

The inequality within one measurement is the arithmetic--harmonic mean inequality. Propagation of the equality to unmeasured directions uses the third common moment in \eqref{eq:three}. With only $m_0,m_1$ fixed, two directions could have the same mean and distinct variances.

\begin{proposition}[Sharp inverse-moment interval]\label{prop:inverse}
Suppose $0<\ell\le a\le b$ and $\ell<\bar a<b$. At fixed $m_0,m_1,m_2$ each $h(n,E)$ lies in the closed interval
\begin{equation}\label{eq:interval}
 \boxed{\quad
 \frac{1}{b}\left[m_0+\frac{(b m_0-m_1)^2}{b m_1-m_2}\right]
 \ \le\ h\ \le\
 \frac{1}{\ell}\left[m_0-\frac{(m_1-\ell m_0)^2}{m_2-\ell m_1}\right] .
 \quad}
\end{equation}
For any feasible triple every value of this interval is attained by a causal isotropic spectrum. If the mean is an endpoint the spectrum is a single line.
\end{proposition}
\begin{proof}
Apply Cauchy--Schwarz to $\sqrt a$ and $1/\sqrt a$ for the two positive measures $(b-a)\dd\nu$ and $(a-\ell)\dd\nu$. This gives
\[
 (b m_0-m_1)^2\le(b m_1-m_2)(b h-m_0),\qquad
 (m_1-\ell m_0)^2\le(m_2-\ell m_1)(m_0-\ell h).
\]
Both denominators in \eqref{eq:interval} are positive by the strict mean bounds and $\ell>0$. Equality requires one interior or opposite endpoint value wherever the respective weight is nonzero. At the lower and upper bounds use, respectively,
\[
 \left\{b,\frac{b m_1-m_2}{b m_0-m_1}\right\},\qquad
 \left\{\ell,\frac{m_2-\ell m_1}{m_1-\ell m_0}\right\}.
\]
The second points are $\bar a-v/(b-\bar a)$ and $\bar a+v/(\bar a-\ell)$. They are allowed since $0\le v\le(b-\bar a)(\bar a-\ell)$ by integrating $(b-a)(a-\ell)\ge0$. Set the mass and mean on each pair. The two-point variance is the product of the distances from the mean, hence equals $v$. Convex combinations preserve the triple and interpolate $h$. Multiplying each scalar law by $Q_n$ gives a causal spectrum by Theorem~\ref{thm:main}. An endpoint mean forces concentration there.
\end{proof}

These are two-node quadrature bounds with a prescribed endpoint \cite{GM}. The assertion of simultaneous realizability here concerns one common scalar value of $h$ in every direction. Prescribing different values in different directions also requires the polynomial conditions of Theorem~\ref{thm:main}.

\section{Two moving speeds and the first polarization splitting}\label{sec:branches}

\subsection{At most two speeds in each direction}

Write $e=(1,0)^\top$ in $\R^2$ and denote the spectral resolution of a symmetric matrix $J$ by $E_J(\dd a)$. We classify the case in which the support of the \emph{whole matrix measure} at almost every direction has at most two points. The two points need not be known or constant.

\begin{theorem}[Classification with two moving speeds]\label{thm:two}
Let $m_0>0$. In the case $v=0$ of \eqref{eq:sca} there is just one speed. If $v>0$, all causal spectra with at most two squared speeds per direction and cone bound $C$ are exactly
\begin{align}
 H_n(\dd a)&=m_0 Q_n\, e^\top E_{J(n)}(\dd a)e,\nonumber\\
 J(n)&=\begin{pmatrix}\bar a&\sqrt v\\ \sqrt v&b(n)\end{pmatrix},
 \qquad b(n)=n^\top L n,\qquad L=L^\top\in\R^{3\times3},
 \label{eq:jacobi}
\end{align}
where $0\le J(n)\le C^2 I$ everywhere and $J(n)>0$ almost everywhere. The static shear has the value
\begin{equation}\label{eq:twoh}
                  h(n,E)=\frac{m_0 b(n)}{\bar a b(n)-v}
\end{equation}
where the denominator is positive. A locally integrable inverse moment on the full sphere requires and suffices that $\bar a\lambda_{\min}(L)>v$.
\end{theorem}

\begin{proof}
If $v>0$ the two points must be distinct almost everywhere, since each scalar measure has nonzero variance. The zeroth and first moments determine both matrix residues at these two points by a nonsingular two by two system. Each is a scalar multiple of $Q_n$. Divide the resulting scalar measure by $m_0$ to obtain a probability measure. In its two-dimensional $L^2$ space use the orthonormal basis $1,(a-\bar a)/\sqrt v$. Multiplication by $a$ has the matrix in \eqref{eq:jacobi} with some real $b(n)$, and the spectral measure of the first basis vector is the given probability measure. Writing $H_3=m_3(n)Q_n$, its third moment is
\begin{equation}\label{eq:m3}
              m_3(n)/m_0=\bar a^3+2\bar a v+v b(n).
\end{equation}

We show that $b(n)$ is quadratic on the unit sphere. The polynomial $s^3H_3$ is the product of $s m_3(n)$ and $s^2 Q_n$. The $11,11$ and $22,22$ entries of the latter are $(p_2^2+p_3^2)^2$ and $(p_1^2+p_3^2)^2$. They are relatively prime. Cross multiplication of the corresponding polynomial entries, initially almost everywhere, gives a polynomial identity. Coprimality implies that $s m_3(n)$ is a homogeneous quadratic polynomial. Equation \eqref{eq:m3} gives the asserted $L$. The spectral bounds extend by continuity, with strict positivity almost everywhere since both speeds are positive there.

Conversely, for $j\ge2$, $(J(n)^j)_{11}$ is a polynomial in $b(n)$ of degree at most $j-2$ apart from the constant contribution $\bar a^j$. Each product visiting index two must use an off-diagonal factor to enter and another to return. Thus multiplication by $s^{j-2}$ makes this moment polynomial in $p$, and $s^2Q_n$ supplies the other two powers of $s$. The first three moments have the required form. Theorem~\ref{thm:main} applies. Matrix inversion gives \eqref{eq:twoh}. If the minimum denominator is zero at $n_0$, it is $O(|n-n_0|^2)$ there and the numerator stays positive. An inverse square singularity is not locally integrable on the two-dimensional sphere. A positive minimum gives a bounded inverse.
\end{proof}

\begin{corollary}[Six directions for the two-speed family]\label{cor:six}
Fix $m_0,\bar a,v>0$ and assume $\bar a\lambda_{\min}(L)>v$ in \eqref{eq:jacobi}. Then
\[
                    b(n)=\frac{v h(n,E)}{\bar a h(n,E)-m_0}.
\]
Six directional shear readings with $nn^\top$ spanning $\Sym_3(\R)$ determine the entire spectrum. On an open set with strict matrix bounds in Theorem~\ref{thm:two}, fewer than six such scalar readings cannot suffice, even adaptively.
\end{corollary}
\begin{proof}
The inversion follows from \eqref{eq:twoh}. The three axes and their three positive pairwise bisectors suffice. Given any shorter transcript at an interior $L$, choose a nonzero symmetric matrix orthogonal to all the queried $nn^\top$. Small multiples added to $L$ preserve the strict bounds and every answer. Deterministic adaptation therefore gives the same transcript. At an untested direction the third moment changes.
\end{proof}

\begin{example}[Distinguishing a front from a force]\label{ex:two}
Take $m_0=1$, $\bar a=2$, $v=1/4$ and $b(n)=2+n_1^2$. The two squared speeds are
\[
       a_\pm(n)=2+\frac{n_1^2}{2}\ \pm\ \frac{\sqrt{1+n_1^4}}{2}.
\]
Both change with direction. The density coefficient stays $2$, while $h=(2+n_1^2)/(15/4+2n_1^2)$ changes from $8/15$ to $12/23$. The largest squared speed is $(5+\sqrt2)/2$, so multiplying that value by the total residue would overestimate the force.
\end{example}

\subsection{Fixed speeds}

\begin{theorem}[First splitting on a fixed list]\label{thm:four}
Suppose the union of the directional supports, up to null sets, is contained in a fixed list of $N$ distinct squared speeds. If $N\le3$, each matrix residue is a constant nonnegative multiple of $Q_n$. At four fixed speeds there are positive causal spectra with different strengths in the two polarizations and with a direction-dependent static shear.
\end{theorem}

\begin{proof}
For $N\le3$ use the first $N$ equations in \eqref{eq:low}. The Vandermonde matrix is independent of direction and invertible, with zero weights allowed for missing atoms.

For four speeds take $a_i=i$, $1\le i\le4$, and $d=(-1,3,-3,1)$. Then
\begin{equation}\label{eq:diff}
 \sum_i d_i a_i^j=0\quad(0\le j\le2),\qquad
 \sum_i d_i a_i^3=6,\qquad \sum_i d_i/a_i=-1/4.
\end{equation}
Let $u=e_1$ in space, set $Y(n)=(n\times u)\odot P_nu$ and put
\begin{equation}\label{eq:four}
 H_n(\{a_i\})=2\left[\Pi_n+\tfrac15 d_i\,Y(n)\otimes Y(n)\right].
\end{equation}
The two factors in $Y$ are transverse and orthogonal. Thus $Y$ is TT and $|Y|^2=(1-n_1^2)^2/2\le1/2$. All four residues are positive definite on the TT plane. The first three perturbation moments vanish. Since
\[
       |p|^3Y(n)=(p\times u)\odot(su-(p\cdot u)p)
\]
is a cubic polynomial, $s^3 Y(n)\otimes Y(n)$ is polynomial and all higher tests hold as well. Such cubic TT columns are related to the Cotton tensor constructions in \cite{HHL,RD}. Theorem~\ref{thm:main} proves causality. At $n=e_3$ the gap between the extremal values of $h$ is $1/40$. At $n=e_1$ it vanishes.
\end{proof}

A scalar variant illustrates the same threshold without splitting the two polarizations. Use $H_n(\{a_i\})=(1+d_i n_1^2/5)Q_n$. Then $m_0=4$, $m_1=10$, $m_2=30$, but $m_3(n)=100+6n_1^2/5$ and $h=25/12-n_1^2/20$. The interval \eqref{eq:interval} at $\ell=1,b=4$ is $[1.9,2.2]$. The scalar variant and \eqref{eq:four} have the same attraction, current coefficient and second moment as the isotropic unit weights at all four speeds.

\begin{proposition}[How far to test the moment conditions]\label{prop:finite}
For a fixed list of $N\ge4$ distinct squared speeds in $(0,C^2]$, it suffices to check the moment conditions through $j=N-1$. This order is necessary in general, even for analytic scalar weights that are strictly positive on the TT plane. Without a bound on the number of speeds no fixed initial segment suffices.
\end{proposition}
\begin{proof}
The equation $\prod_{i=1}^N(a-a_i)=0$ on the support gives a constant-coefficient recurrence for the moments. For $j\ge N$, multiply this recurrence by $s^j$. Terms of order $k\ge2$ are polynomial by induction after multiplication by $s^{j-k}$. For $k=0,1$ use the polynomial $s^2 Q_n$ and \eqref{eq:low}. This proves sufficiency.

For sharpness put $d_i=1/\prod_{l\ne i}(a_i-a_l)$. Comparing leading coefficients in Lagrange interpolation gives $\sum_i d_i a_i^k=0$ for $k<N-1$ and one for $k=N-1$. Use residues
\[
                     (1+\epsilon d_i n_1^{2N})Q_n
\]
with $\epsilon>0$ small. Every earlier moment is unchanged from the constant unit weights. At $j=N-1$ the trace of the perturbation after multiplication by $s^{N-1}$ is $4\epsilon p_1^{2N}/s$, which is not polynomial. Theorem~\ref{thm:main} excludes a causal completion. Taking arbitrarily large $N$ proves the last claim.
\end{proof}

\begin{proposition}[Optimal sampling for scalar residues]\label{prop:sampling}
Fix $N\ge4$ distinct squared speeds $a_i>0$ and consider causal spectra of the form $H_n(\{a_i\})=w_i(n)Q_n$. A directional observation returns all $N$ weights. The least number of directions sufficient in the worst case to recover the spectrum is
\[
               D_N=\binom{2N-4}{2}=(N-2)(2N-5).
\]
It is also the minimum for reconstructing the entire scalar static shear function from shear readings alone. Both lower bounds hold even with deterministic adaptation, with all moments through order $N-2$ given as functions of direction and with strictly positive weights.
\end{proposition}
\begin{proof}
Write $m_j(n)=\sum_i a_i^j w_i(n)$. For $3\le j\le N-1$ the coprime entries of $s^2Q_n$ used in Theorem~\ref{thm:two} show that $s^{j-2}m_j(n)$ is polynomial. On the sphere, all moments through order $N-1$ thus belong to the restrictions of homogeneous polynomials of degree $2N-6$, using powers of $s$ to raise lower degrees. Vandermonde inversion puts all weights in this same space, hence also their inverse moment. Restriction is injective by homogeneity. The dimension $D_N$ is the familiar count for even spherical polynomials of this degree, as in antipodal sampling \cite{BKK}. Here the degree bound follows from causality. An explicit choice takes the directions of $(i,j,1)$ for nonnegative integers $i,j$ with $i+j\le 2N-6$. By homogeneity these yield ordinary bivariate polynomial data of total degree at most $2N-6$. A polynomial vanishing on the grid vanishes on the whole line $y=0$. Divide by $y$ and translate $y=1$ to zero to repeat on the smaller grid. Induction gives uniqueness and both upper bounds.

For either observation scheme, run fewer than $D_N$ queries on the constant weights $w_i=1$. Choose a nonzero function $F$ in this space vanishing at every queried direction. With $d_i$ as in the preceding proof, perturb to
\[
                  w_i(n)=1+\epsilon d_i F(n).
\]
Small $\epsilon>0$ preserves positivity. Only the moment of order $N-1$ changes among the first $N$ moments. Its increment $\epsilon F$ passes the polynomial test since $s^{N-3}F(n)$ is polynomial. Proposition~\ref{prop:finite} gives causality. The shear changes by $\epsilon F(n)\sum_i d_i/a_i$, and the sum equals $(-1)^{N-1}/\prod_i a_i$ by partial fractions of $1/\prod_i(x-a_i)$ at $x=0$. All queried answers stay unchanged, including the directions subsequently chosen from them. The spectra and shear functions differ elsewhere.
\end{proof}

For $N=4$ the number is six, as for two moving speeds, for a different reason. For unbounded $N$ even full spectral observations in any fixed finite number of directions can miss anisotropy. This does not affect the equality test of Theorem~\ref{thm:oneshear}, whose hypothesis singles out a boundary of the moment set.

\subsection{Splitting while preserving the trace of every residue}

The four-speed construction changes the polarization trace at individual speeds. If this trace is prescribed to be independent of direction, the threshold changes. We first give the polynomial obstruction needed for the sharper statement.

\begin{lemma}[A rank-four polynomial obstruction]\label{lem:rank4}
Let $W(p)$ be a self-adjoint TT operator as in Lemma~\ref{lem:quartic}, now homogeneous of degree six. If $\Tr W(p)=0$ then $W=0$.
\end{lemma}
\begin{proof}
At each real nonzero $p$ choose orthogonal transverse unit vectors $u,v$. Put $F=uu^\top-vv^\top$ and $G=uv^\top+vu^\top$. A traceless self-adjoint operator on the TT plane lies in the span of
\[
            F\otimes F-G\otimes G,\qquad F\otimes G+G\otimes F .
\]
These are the real and imaginary parts of $(u+\ii v)^{\otimes4}$. Thus, as a four-index tensor, $W$ is fully symmetric, transverse and traceless in any pair of indices. These are polynomial identities and extend to complex momenta with the bilinear dot product.

This reduction relates the obstruction to the completeness of the three-dimensional higher spin Cotton tensor \cite[\S3.2 and Appendix B]{HHL}. A fully symmetric transverse trace-free symbol of rank four would give a linear invariant of a spin-four potential under symmetrized gradients and trace shifts. Order six is below the spin-four Cotton order seven. We give a direct degree argument. Parametrize the complex unit sphere by
\begin{gather*}
 k=\frac{(z+w,-\ii(z-w),1-zw)}{1+zw},\\
 A(z)=(1-z^2,\ii(1+z^2),-2z),\qquad
 B(w)=(1-w^2,-\ii(1+w^2),-2w).
\end{gather*}
The vectors $A,B$ are null and transverse to $k$, and $A\cdot B=2(1+zw)^2$. For $1+zw\ne0$ a symmetric trace-free fourth tensor on this plane is a combination of $A^{\otimes4}$ and $B^{\otimes4}$. Indeed taking the trace kills the two pure powers and maps the three mixed symmetrized products to independent second powers up to nonzero factors.

Fix $w\ne0$ and project modulo the line $\C B(w)^{\otimes4}$. The projection of $(1+zw)^6 W(k)$ is a vector polynomial in $z$ of degree at most six, pointwise collinear with the projection of $A(z)^{\otimes4}$. The latter has degree eight and has just one common zero of its components, a simple zero at $z=-1/w$. To verify this, $A_1-\ii A_2=2$ and $A_3=-2z$ give an injective projective parametrization with nonzero derivative. The vector $B(w)$ is proportional to $A(-1/w)$ and is not proportional to the coefficient of $z^2$ in $A(z)$. A fourth tensor power preserves these facts, since its derivative can be proportional to the fourth power only when the original derivative is proportional to the vector.

Dividing the projected fourth power by $z+1/w$ leaves a degree-seven vector polynomial with coprime components. Any polynomial vector collinear with it on a dense open set is its polynomial multiple, by a B\'ezout combination of the components. Degree six therefore forces the projected $W$ to vanish. Interchanging $z,w$ and the roles of $A,B$ gives the other vanishing projection. The lines are independent for $1+zw\ne0$. Taking $w=\bar z$ covers a dense subset of the real unit sphere. Homogeneity finishes the proof.
\end{proof}

\begin{theorem}[Five fixed speeds with fixed traces]\label{thm:five}
Under the hypotheses of Theorem~\ref{thm:four}, also assume that the trace of the residue at each listed speed is independent of direction. Four fixed speeds then force constant scalar weights times $Q_n$. Five suffice for polarization splitting at fixed traces.
\end{theorem}
\begin{proof}
Subtract the trace part $(\Tr H_n(\{a_i\})/4)Q_n$ from each residue. The first three moments of the differences vanish by \eqref{eq:low}. The third-power moment multiplied by $s^3$ is a degree-six traceless TT operator by \eqref{eq:high} and the constant-trace assumption. Lemma~\ref{lem:rank4} makes it zero. Vandermonde inversion proves the claim through four speeds.

For $a_i=i$, $1\le i\le5$, let $d=(1,-4,6,-4,1)$, $X=\Pi_n(e_1e_1^\top)$ and
\[
       Z_n=X\otimes X-\tfrac12|X|^2\Pi_n,\qquad
       H_n(\{a_i\})=2[\Pi_n+d_i Z_n/5].
\]
The two eigenvalues of $Z_n$ on the TT plane are $\pm |X|^2/2$ and $|X|^2=(1-n_1^2)^2/2$. Hence the residues are positive there and have constant trace. The fourth difference annihilates powers zero through three. Both $s^2X$ and $s^2|X|^2$ are polynomial, so $s^4 Z_n$ is polynomial. This gives every remaining moment condition. Since $\sum d_i/a_i=1/5$, the two extremal values of $h$ differ by $1/50$ at $n=e_3$.
\end{proof}

Thus measuring the summed intensity of both polarizations at each of several fronts need not detect the anisotropy of the exchange. These thresholds use a common finite list of possible speeds. They do not count microscopic fields or imply that a finite list suffices to describe a continuum spectrum.

\section{What an electric experiment by itself can miss}\label{sec:electric}

There is a difference between requiring cone support on the open set $t>0$ and checking a retarded distribution across $t=0$. The latter condition becomes especially strong when the instantaneous response must be defined on the original stresses.

\begin{proposition}[Electric tests of a given completion]\label{prop:liftE}
Let a translation invariant tempered exchange on the original stresses be retarded, allowing arbitrary terms at time zero. If its complete electric--electric kernels have support in $\Gamma_C$ for all $U',U$, it passes the cone test on every compact conserved pair.
\end{proposition}
\begin{proof}
For any conserved $T$ with spatial block $S$, \eqref{eq:cons} gives $z^2T=\cE_S$ with $S$ now a matrix of profiles. Thus twice differentiating any compact conserved preparation in time produces a sum of electric tests up to sign, without enlarging its support. Fix a source and receiver with no future-cone contact, and translate the receiver in time by $\tau$. Let $f(\tau)$ be the pairing. It is smooth and zero for sufficiently negative $\tau$ by retardation. Separation holds for all $\tau\le0$ and on a neighborhood of zero by compactness. Translation invariance moves two of the four derivatives of $f$ onto the source. Both differentiated legs are electric, so $f^{(4)}(\tau)=0$ throughout that interval. Since a polynomial vanishing on a half-line is zero, $f(0)=0$.
\end{proof}

\subsection{An exceptional unbounded tail}

In contrast, suppose one measures only the electric kernels at $t>0$. Consider the isotropic scalar subclass
\[
       H_n(\dd a)=Q_n\,(c\mapsto c^2)_\#\mu(\dd a)
\]
where $\mu$ is a finite positive measure on \emph{speed} $c>0$. Here $\#$ denotes pushforward. Write $P_4(p)=s^2Q_n$. A completion on the electric potentials alone can use an instantaneous kernel on those potentials, without requiring it to arise from one on the original stress entries.

\begin{theorem}[The entire invisible high-speed tail]\label{thm:tail}
The electric--electric kernels at $t>0$ obey the cone bound $C$ exactly when
\begin{equation}\label{eq:tail}
            \left.\dd\mu(c)\right|_{c>C}=A_*\,\frac{\dd c}{c^2},
                       \qquad A_*\ge0 .
\end{equation}
For a causal extension on these potentials, the coefficient of the nonpolynomial static multiplier
$(p^\top U'p)(p^\top Up)/s$ is then
\begin{equation}\label{eq:tailg}
              g_{\rm el}=\int_{(0,C]}c^2\,\dd\mu(c)-A_* C .
\end{equation}
It can be negative. A finite first speed moment excludes the exceptional tail. No finite moment of order $0\le\alpha<1$ suffices for this exclusion. A tail with $A_*>0$ is incompatible with a causal completion on the original stresses.
\end{theorem}

\begin{proof}
At fixed $t>0$ the electric kernel is $P_4(-\ii\nabla)$ applied to the radial measure
\[
             L_t=t\int c^4\sigma_{ct}\,\dd\mu(c).
\]
Indeed this holds on truncating $c$ by \eqref{eq:threeprobes}. On any compact subinterval of $t>0$ the measures converge on Schwartz tests uniformly, by rapid decay at radius $ct$. This justifies the formula without a fourth moment. At $t=1$ the trace of $P_4$ is $4s^2$, so exterior cone support implies that $L_1$ has a radial biharmonic density $h(r)$ for $r>C$. The proof of Lemma~\ref{lem:cap} gives
\[
        h(r)=d_{-1}/r+d_0+d_1r+d_2r^2,\qquad
        \dd\mu(c)=4\pi c^{-2}h(c)\,\dd c\quad(c>C).
\]
Finiteness and positivity remove the linear and quadratic terms. The $11,11$ component of the differential operator is $(\partial_2^2+\partial_3^2)^2$. On $1/r$ off zero it equals $\partial_1^4(1/r)$, which takes the value $24/r^5$ on the positive first axis. Thus $d_{-1}=0$. This proves \eqref{eq:tail}.

Conversely the measure $A_*\dd c/c^2$ on the whole positive half-line, after weighting by $t c^4$ and averaging over the spheres, gives constant spatial density $A_*/(4\pi t^2)$ at each $t>0$. The operator $P_4(-\ii\nabla)$ annihilates it. This subtraction is made only in the weighted electric kernel. The finite signed measure
\[
       \dd\tau(c)=\one_{(0,C]}(c)c^4
                    \big(\dd\mu(c)-A_*\,\dd c/c^2\big)
\]
therefore gives a causal extension $P_4(p)\int G_{c^2}(t,p)\dd\tau(c)$. The inverse moment $\int c^{-2}\dd\tau$ is absolutely convergent and equals \eqref{eq:tailg}. At zero frequency the multiplier is $g_{\rm el}s Q_n$. In $U':sQ_n U$ all terms are polynomial except the indicated product of quadratic forms divided by $s$. Two causal extensions on the potentials differ by a spacetime contact, so this coefficient is unique. Increasing $C$ leaves it unchanged by \eqref{eq:tail}.

A pure tail gives $g_{\rm el}=-A_* C$ and has all nonnegative moments of order below one. Its first moment diverges. Finally Proposition~\ref{prop:liftE} and Lemma~\ref{lem:cap} exclude any nonzero such tail if the completion is required on the original stress tensors.
\end{proof}

This example explains why a bound on wave speeds cannot be presumed from a family of differentiated measurements without checking the family. In Theorem~\ref{thm:main}, magnetic tests give the bound directly from the finite total residue.

\subsection{A second boundary of the inference}

Even a single additional delayed scalar can change the answer. To any causal exchange add
\[
                    \kappa R_b(z,p)\,\rho'\rho,\qquad b>0,\quad\kappa>0 .
\]
This is causal with the enlarged speed bound $\max(C,\sqrt b)$. It is invisible on pure TT stresses, yet changes $g$ by $\kappa/b$. It appears in the electric tests on conserved preparations. Thus the complete delayed response in the hypothesis cannot be replaced by a measurement of the TT-to-TT block alone. Positivity of the TT residues does not impose a sign on an independent interaction outside the model.

\section{The static limit of a family of responses}\label{sec:limits}

The preceding theorems refer to a specified exchange. A common application identifies its wave data by a long-wavelength limit at positive scaled frequency. The zero-frequency response measured before taking that limit can differ. In the following scalar result positive spectral weights are an additional hypothesis on the measured diagonal channel. They are not automatic for arbitrary pairs of conserved stresses after including constraints.

\subsection{An exact defect formula with polynomial subtractions}

Let $d$ be a fixed nonnegative integer. For $y>0$ suppose
\begin{equation}\label{eq:stieltjes}
 f_l(y)=P_l(y)+\int_{(0,\infty)}\frac{\dd\mu_l(\lambda)}{\lambda+y},
 \qquad \deg P_l\le d,\qquad \mu_l\ge0 .
\end{equation}
The polynomials are real and all integrals here are finite at $y>0$. We allow $f_l(0)=+\infty$ by monotone extension of the integral. Assume $f_l(y)\to f(y)$ for every $y>0$ and $f(0)=\lim_{y\downarrow0}f(y)$ is finite. No bound on the coefficients of $P_l$ is imposed. For each $\epsilon>0$ write
\[
                 L_l(\epsilon)=
                 \int_{(0,\epsilon]}\frac{\dd\mu_l(\lambda)}{\lambda}.
\]

\begin{theorem}[Static defect]\label{thm:defect}
Under \eqref{eq:stieltjes} both identities hold in the extended real sense,
\begin{align}
 \limsup_l(f_l(0)-f(0))&=\lim_{\epsilon\downarrow0}\limsup_l L_l(\epsilon),
 \label{eq:limsup}\\
 \liminf_l(f_l(0)-f(0))&=\lim_{\epsilon\downarrow0}\liminf_l L_l(\epsilon).
 \label{eq:liminf}
\end{align}
In particular convergence of the static readings to $f(0)$ is equivalent to uniform smallness of the low inverse moment in \eqref{eq:limsup}. The defect, when it exists, is nonnegative.
\end{theorem}

\begin{proof}
Take $N=d+1$ distinct positive nodes $y_1,\dots,y_N$ and put $W(\lambda)=\prod_i(\lambda+y_i)^{-1}$, $w=W(0)$. For $0\le y<\min_i y_i$ the signed divided difference is
\begin{equation}\label{eq:diffquot}
 D_l(y)=(-1)^N f_l[y,y_1,\ldots,y_N]
        =\int \frac{W(\lambda)}{\lambda+y}\,\dd\mu_l(\lambda).
\end{equation}
Indeed the divided difference kills $P_l$, and the resolvent identity gives the last expression by induction. At zero read it by a right limit. For $y>0$ the left side tends to the corresponding divided difference $D(y)$ of $f$, which is continuous at zero. In the linear combination defining $D_l(0)$ the coefficient of $f_l(0)$ is $w$. Thus
\begin{equation}\label{eq:recover}
             D_l(0)-D(0)=w(f_l(0)-f(0))+o(1),
\end{equation}
where the error involves only the fixed nodes.

The difference $D_l(0)-D_l(y)$ integrates $W(\lambda)y/(\lambda+y)$ against $\dd\mu_l/\lambda$. Splitting at $\epsilon$ gives the finite-scale inequalities
\begin{equation}\label{eq:finitebounds}
 W(\epsilon)\frac{y}{\epsilon+y}L_l(\epsilon)
 \le D_l(0)-D_l(y)
 \le w L_l(\epsilon)+\frac{y}{\epsilon}D_l(y).
\end{equation}
For the upper bound use $1/\lambda\le1/\epsilon$ on the upper part after factoring out the integrand of $D_l(y)$. Take either upper or lower limits in $l$. On the right let $y\downarrow0$ first at fixed $\epsilon$, then $\epsilon\downarrow0$. On the left take $\epsilon\downarrow0$ first at fixed $y$, then $y\downarrow0$. The two bounds agree by continuity of $D$, and \eqref{eq:recover} proves the identities.
\end{proof}

The sufficient direction was obtained in \cite[Vol.~9, Prop.~X.7.3]{RD}. Equations \eqref{eq:limsup}--\eqref{eq:finitebounds} also give necessity, the exact size of any residual force and bounds at a finite frequency. For a finite matrix of responses with positive matrix measures, convergence of every static diagonal in a fixed basis to its own limiting zero-frequency extension suffices for the low inverse-moment condition on all vectors, by positivity and the trace bound. Signed cross responses alone do not have this implication.

\subsection{A positive local example with an exact cone}

A quadratic dispersion produced by a fourth-order spatial operator gives a slow branch, but the corresponding continuum equation need not have a finite propagation speed. We instead use a coupled second-order system, adapting the local chains of \cite[Vol.~14, P506--P507 and P512]{RD} to a density experiment. For one copy take a scalar $u$ and a vector $v$ with unit kinetic coefficients and free energy
\begin{equation}\label{eq:chain}
 \tfrac12\int_{\R^3}\big(|\dot u|^2+|\dot v|^2+
                    |\nabla u-v|^2+|\nabla v|^2\big)\,\dd x .
\end{equation}
Use three independent copies indexed by $i=1,2,3$ and couple the density to the local observable $O=\sum_i\partial_i u_i$ with strength $\sqrt\kappa$ at each end, $\kappa>0$. This defines an additional density channel on conserved sources.

\begin{proposition}[An arbitrary hidden positive force]\label{prop:chain}
The free equations have propagation speed at most one and positive stiffness for $p\ne0$. At Laplace frequency $\zeta>0$ the added density response is
\begin{equation}\label{eq:chainresponse}
 \chi(\zeta,p)=\kappa s\,\frac{\zeta^2+1+s}
                  {(\zeta^2+s)(\zeta^2+1+s)-s}.
\end{equation}
The scaled response $f_s(y)=s\chi(\sqrt{sy},p)$ tends to zero at each fixed $y>0$ as $s\downarrow0$, whereas $f_s(0)\to\kappa$. At all nonzero separations the static potential is shifted by the attractive coefficient $\kappa$.
\end{proposition}

\begin{proof}
The energy is a sum of squares and is definite at nonzero momentum. The equations have principal part the diagonal unit wave operator. The remaining terms are zeroth or first spatial derivatives with constant coefficients. For smooth source-free evolution in a backward unit cone, integrate $(|\dot U|^2+|\nabla U|^2+|U|^2)/2$ for $U=(u,v)$ on the shrinking sections. The boundary term $\dot U\cdot\partial_n U$ is bounded by the energy lost to the moving boundary. All volume terms in the derivative are bounded by a constant times the section energy. Gronwall's inequality gives zero there for zero initial data. Approximation of compact sources or the retarded fundamental solution then gives the same cone bound. Spatial derivatives in the source and receiver preserve it.

After a phase change the longitudinal stiffness on the scalar and the longitudinal vector component is
\[
                  \begin{pmatrix}s&-\sqrt s\\-\sqrt s&1+s\end{pmatrix}.
\]
The transverse components decouple. Take the upper left resolvent entry and sum the squared derivative factors $p_i^2$. This gives \eqref{eq:chainresponse}. In particular
\begin{equation}\label{eq:scaling}
 \chi(0,p)=\kappa(1/s+1),\qquad
 f_s(y)=\kappa\,\frac{s[1+s(1+y)]}{y+s(1+y)^2}.
\end{equation}
The constant in $\chi(0,p)$ is a spatial contact. The two limits in the assertion follow. Diagonalizing the stiffness shows that \eqref{eq:stieltjes} holds with positive weights. Its eigenvalues are
\[
 \lambda_\pm(s)=\tfrac12(1+2s\pm\sqrt{1+4s}),\qquad
 \lambda_-(s)\sim s^2,\quad\lambda_+(s)\to1.
\]
In the variable $y$ the nodes are $\lambda_\pm(s)/s$. The lower one is asymptotic to $s$ with weight asymptotic to $\kappa s$, since the scalar spectral projection there tends to one. Its inverse moment tends to $\kappa$ although its mass vanishes.
\end{proof}

For fixed $t$ on the scaled time axis, the sine responses of this scaled spectral measure are bounded in magnitude by $\kappa s\,t$ for $t>0$, since its total weight is $\kappa s$. Thus even their convergence on bounded scaled time windows misses the force. Adding this system to a causal tensor exchange preserves a finite cone. The added mode lies outside the exact homogeneous TT hypothesis and disappears in the dynamic scaling limit. This is why Theorem~\ref{thm:static} applied to that limit by itself cannot fix the microscopic static reading.

\section{Checks, interpretation and open questions}

The companion calculation gives an algebraic check on the angular restrictions. Expand a symmetric operator on trace-free spatial matrices in the fifteen symmetric pairs of five fixed basis vectors, with polynomial coefficients of degree $d$. Contract the first output index with $p$ and equate all monomial coefficients to zero. Self-adjointness imposes transversality on the other slot. In the last two rows below also set the operator trace to zero. Exact rational elimination gives
\begin{center}
\begin{tabular}{@{}lrrr@{}}
\toprule
Polynomial space & Unknowns & Rank & Nullity\\
\midrule
Degree four, symmetric TT & 225 & 224 & 1\\
Degree six, traceless TT operator & 420 & 420 & 0\\
Degree eight, traceless TT operator & 675 & 655 & 20\\
\bottomrule
\end{tabular}
\end{center}
The first two nullities agree with Lemmas~\ref{lem:quartic} and \ref{lem:rank4}. The proofs of the thresholds do not rely on these ranks. In the slow system with $\kappa=1$ and $|p|=10^{-4}$, the scaled response at $y=1$ is about $10^{-8}$ while $f_s(0)=1.00000001$. Positivity, finite propagation and small dynamic error coexist with a static error of order one.

The results distinguish three measurements. The fastest contributing wave fixes the least spherical cone. The first squared-speed moment fixes the static attraction under the complete delayed-signal assumption. An inverse moment measures static shear. Even full agreement of arrival times does not calibrate the stress vertices or establish exhaustion by the TT spectrum. The relevant quantities are responses to the same conserved source at the two ends, in the same units.

Several problems remain. An extension to asymmetric frequency sheets would need to track the odd time data separately. Spatial dispersion beyond exact homogeneity would require a scale-dependent replacement of the polynomial moment test. Finally the existence of a causal response kernel is weaker than construction of a local positive Hamiltonian realizing its source and receiver. The present results do not supply the microscopic origin of the conserved stress, establish a common matter metric or determine wave self-coupling.

\paragraph{Reproducibility.}
The standalone program \texttt{RD11\_Checks\_v1.py} checks the polynomial ranks, conserved-source identities, polarized examples, directional sampling, moment bounds, the exceptional electric tail and the static defect. It requires NumPy and SymPy.

\paragraph{Funding.}
This work was supported by the National Natural Science Foundation of China (grant number 12571003).

\paragraph{Author contributions and use of AI.}
Yangcheng Li formulated the research question within the
\emph{Relational Dynamics} project and directed the investigation.
OpenAI ChatGPT assisted with literature searches and comparisons,
the development and checking of proofs and examples, the writing
and execution of verification code, and the drafting and revision
of the manuscript.

\medskip
\begingroup
\fontsize{10pt}{11.8pt}\selectfont

\endgroup

\begin{thebibliography}{99}
\rightskip=0pt plus 1.5em
\setlength{\parsep}{0pt}\setlength{\parskip}{0pt}
\setlength{\itemsep}{2pt plus .4pt minus .4pt}
\bibitem{Weinberg} S. Weinberg, Photons and gravitons in $S$-matrix theory: derivation of charge conservation and equality of gravitational and inertial mass, \emph{Phys. Rev.} \textbf{135} (1964), B1049--B1056. \href{https://doi.org/10.1103/PhysRev.135.B1049}{doi:10.1103/PhysRev.135.B1049}.
\bibitem{HS} M. P. Hertzberg and M. Sandora, Special relativity from soft gravitons, \emph{Phys. Rev. D} \textbf{96} (2017), 084048. \arx{1704.05071}.
\bibitem{HLS} M. P. Hertzberg, J. A. Litterer and M. Sandora, Symmetries from locality. II. Gravitation and Lorentz boosts, \emph{Phys. Rev. D} \textbf{102} (2020), 025023. \arx{2005.01744}.
\bibitem{CL} Y.-Z. Chu and Y.-W. Liu, The transverse-traceless spin-2 gravitational wave cannot be a standalone observable because it is acausal, \emph{Class. Quantum Grav.} \textbf{37} (2020), 055001. \arx{1902.03294}.
\bibitem{BJV} J. Beltr\'an Jim\'enez, F. Piazza and H. Velten, Piercing the Vainshtein screen with anomalous gravitational wave speed: constraints on modified gravity from binary pulsars, \emph{Phys. Rev. Lett.} \textbf{116} (2016), 061101. \arx{1507.05047}.
\bibitem{Jacobson} T. Jacobson, Einstein-aether gravity: a status report, \emph{PoS} \textbf{QG-Ph} (2007), 020. \arx{0801.1547}.
\bibitem{KM} V. A. Kosteleck\'y and M. Mewes, Testing local Lorentz invariance with gravitational waves, \emph{Phys. Lett. B} \textbf{757} (2016), 510--514. \arx{1602.04782}.
\bibitem{RD} Y. Li, \emph{Relational Dynamics and the Emergence of Physical Structure}, second, expanded edition w002, 1 January 2027, \href{https://liyc-math.github.io/unification.html}{project page}. Vol.~9, C117, Part XXXIX, \href{https://liyc-math.github.io/unification/r000002-748e90a97e21/volume-09.pdf\#page=653}{\S\S X.5--X.7, printed pp.~8398--8403}, also \href{https://liyc-math.github.io/unification/r000002-748e90a97e21/volume-09.pdf\#page=790}{\S AC.3} and \href{https://liyc-math.github.io/unification/r000002-748e90a97e21/volume-09.pdf\#page=895}{\S\S AF.16--17}. Vol.~11, C144, Part LXVI, \href{https://liyc-math.github.io/unification/r000002-748e90a97e21/volume-11.pdf\#page=522}{\S\S AY.49--51, printed pp.~9462--9464}. Vol.~14, S10, \href{https://liyc-math.github.io/unification/r000002-748e90a97e21/volume-14.pdf\#page=853}{P506--P512} and \href{https://liyc-math.github.io/unification/r000002-748e90a97e21/volume-14.pdf\#page=888}{\S\S410--411, P524--P527, volume pp.~888--897}.
\bibitem{RD05} Y. Li, \emph{Reconstructing Linearized Gravity from Matter Transport and Static Attraction}, RD05, version 3, \href{https://liyc-math.github.io/unification.html}{Relational Dynamics series}.
\bibitem{RD06} Y. Li, \emph{When Do Interacting Matter Fields Determine a Common Spacetime Metric?}, RD06, version 3, \href{https://liyc-math.github.io/unification.html}{Relational Dynamics series}.
\bibitem{RD08} Y. Li, \emph{Finite Matter Tests and the Reconstruction of Nonlinear Einstein Dynamics}, RD08, version 2, \href{https://liyc-math.github.io/unification.html}{Relational Dynamics series}.
\bibitem{Helgason} S. Helgason, The Radon transform on Euclidean spaces, compact two-point homogeneous spaces and Grassmann manifolds, \emph{Acta Math.} \textbf{113} (1965), 153--180. \href{https://doi.org/10.1007/BF02391776}{doi:10.1007/BF02391776}.
\bibitem{Ludwig} D. Ludwig, The Radon transform on Euclidean space, \emph{Comm. Pure Appl. Math.} \textbf{19} (1966), 49--81. \href{https://doi.org/10.1002/cpa.3160190105}{doi:10.1002/cpa.3160190105}.
\bibitem{GM} G. H. Golub and G. Meurant, \emph{Matrices, Moments and Quadrature with Applications}, Princeton University Press, 2010.
\bibitem{Hormander} L. H\"ormander, \emph{The Analysis of Linear Partial Differential Operators I}, 2nd ed., Springer, 1990, \S\S2.3 and 7.3.
\bibitem{PW} R. E. A. C. Paley and N. Wiener, \emph{Fourier Transforms in the Complex Domain}, American Mathematical Society Colloquium Publications \textbf{19}, 1934.
\bibitem{BKK} A. P. Bates, Z. Khalid and R. A. Kennedy, An optimal dimensionality sampling scheme on the sphere for antipodal signals in diffusion magnetic resonance imaging, \emph{Proc. ICASSP} (2015). \arx{1502.07099}.
\bibitem{HHL} M. Henneaux, S. H\"ortner and A. Leonard, Higher spin conformal geometry in three dimensions and prepotentials for higher spin gauge fields, \emph{J. High Energy Phys.} \textbf{01} (2016), 073. \arx{1511.07389}.
\end{thebibliography}
\end{document}